\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[margin=28mm]{geometry}

\usepackage{graphicx}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\orb}{\mathcal O}
\newcommand{\E}{\mathbb E}
\title{The whole in part: geometric aggregation over relabelings in pairwise comparisons}
\author{S\'andor Boz\'oki, Zsombor Sz\'adoczki, Vitaliy Tsyganok}\date{}
\begin{document}\maketitle
\begin{abstract}
For a complete reciprocal pairwise comparison matrix, geometric aggregation over all spanning trees yields the logarithmic least squares priority vector. We show that the identity holds separately for every tree shape. Fix any tree and average over its distinct labelings, keeping the comparison matrix fixed. The proof roots all paths at one alternative. Contributions from edges away from the root cancel under endpoint transpositions, while each possible first step has mean multiplicity one. Consequently, any probability distribution on tree shapes gives the same geometric aggregate if labeling is conditionally uniform. The spanning-tree representation of incomplete logarithmic least squares extends this result to every connected graph shape and every row of connected labeled graphs with a fixed edge count. The results hold in the additive and fuzzy settings, too. 
\end{abstract}
\section{Introduction}

Tsyganok \cite{Tsyganok2000,Tsyganok2010} first proposed deriving weights from pairwise comparisons by enumerating all minimally connected comparison sets, computing a priority vector for each, and aggregating the resulting vectors. In graph-theoretic terms, these sets are precisely the spanning trees of the comparison graph. 

A spanning tree selects just enough comparisons to determine a priority vector up to scale. If judgments are inconsistent, changing the tree can change that vector. Yet geometric aggregation over all trees recovers the row geometric mean \cite{lundy}. Does this equality rely on a balance between stars, paths and more highly branched trees, or does it hold within each shape separately?

We answer the latter question affirmatively. Section~\ref{sec:graphs} then extends the result to all connected graph shapes and all feasible edge counts. In particular, a path and a star use comparisons in very different ways but yield the same aggregate under uniform relabeling. The distinction is between the aggregate and its constituents: the result says nothing about agreement between individual estimates. We prove the identity directly for one coordinate at a time and then examine which features of the sampling rule are essential.
\section{Related work}
Siraj, Mikhailov and Keane \cite{siraj} formulated a graph-based enumeration of preference vectors from minimally sufficient sets of judgments. Their approach considers both the mean of the generated preferences and their dispersion. The choice of averaging operation matters: taking an arithmetic average of priorities is generally different from taking an arithmetic average of their logarithms.

Lundy, Siraj and Greco \cite{lundy} established the equivalence of the geometric spanning-tree aggregate and the row geometric mean for complete comparisons. Boz\'oki and Tsyganok \cite{bt} proved the corresponding least squares identities for connected incomplete comparisons as well, treating both additive and multiplicative data. These results concern aggregation over the full set of available spanning trees.

The question here concerns a different restriction. We retain a complete comparison matrix but restrict the set of trees to a single isomorphism class. The all-tree identity alone does not imply the conditional identity: a weighted average of class means can equal a target even when individual class means differ from it. Conversely, averaging the classwise result with weights proportional to class sizes immediately gives the complete all-tree identity. The argument below uses arbitrary vertex permutations and therefore does not replace the incomplete-graph theorem of \cite{bt}.
\section{Notation and preliminary results}
Let $V=\{1,\ldots,n\}$, $n\ge2$, and let $A=(a_{uv})$ be positive and reciprocal, so $a_{vu}=1/a_{uv}$. Write $b_{uv}=\log a_{uv}$; then $b_{vu}=-b_{uv}$ and $b_{uu}=0$. No transitivity assumption is made. For a connected simple graph $G$ on $V$, define
\begin{equation}\label{eq:objective}
 Q_G(y)=\sum_{\substack{\{u,v\}\in E(G)\\u<v}}(y_u-y_v-b_{uv})^2,
 \qquad H=\{y\in\mathbb R^n:\textstyle\sum_i y_i=0\}.
\end{equation}
Let $y^G$ minimize $Q_G$ on $H$ and put $w_i^G=\exp(y_i^G)$. Thus $\prod_i w_i^G=1$. The quadratic part is positive definite on $H$: if all edge differences vanish, connectivity makes the vector constant, and centering makes it zero. Hence the minimizer exists and is unique.
\begin{lemma}\label{lem:basic}
For the complete graph, $y_i^{K_n}=n^{-1}\sum_k b_{ik}$. For a tree $T$, let $P_T(i,j)$ denote the directed path from $i$ to $j$, empty when $i=j$. Then
\begin{equation}\label{eq:root}
 ny_i^T=\sum_{j\in V}(y_i^T-y_j^T)=\sum_{j\in V}\sum_{(u,v)\in P_T(i,j)} b_{uv}.
\end{equation}
\end{lemma}
\begin{proof}
On $K_n$, half the $i$th partial derivative of \eqref{eq:objective} is $ny_i-\sum_k y_k-\sum_k b_{ik}$. The vector of row means belongs to $H$ by skew symmetry and makes every derivative zero.

On a tree, assign an arbitrary value at a root and set $y_v=y_u-b_{uv}$ for each child $v$ of $u$. Unique paths make these assignments consistent. Subtracting the mean preserves every edge difference and gives objective value zero on $H$. Summing the edge differences along a path telescopes to $y_i^T-y_j^T$. Summing over destinations and using centering gives \eqref{eq:root}.
\end{proof}
\section{Aggregation within a tree shape}
Fix a spanning tree $T_0$ of $K_n$. Write $\orb=\{\sigma T_0:\sigma\in S_n\}$, where $\sigma$ replaces every edge $\{u,v\}$ by $\{\sigma(u),\sigma(v)\}$. Distinct edge sets are counted once. Only the tree is relabeled: an edge with endpoints $u,v$ always uses the original comparison $a_{uv}$. Every distinct tree is generated by the same number of permutations, namely the order of the automorphism group of $T_0$.
\begin{theorem}\label{thm:main}
For each $i\in V$ and every choice of $T_0$,
\begin{equation}\label{eq:main}
 \left(\prod_{T\in\orb}w_i^T\right)^{1/|\orb|}
 =w_i^{K_n}=\left(\prod_{k=1}^n a_{ik}\right)^{1/n}.
\end{equation}
\end{theorem}
\begin{proof}
Fix the root $i$ and take $T$ uniformly from $\orb$. Every permutation acts bijectively on $\orb$, so relabeling preserves this law. We average the right-hand side of \eqref{eq:root} by separating edges according to whether they meet the root.

\paragraph{Edges away from the root.} For distinct $u,v\ne i$, let $d_{uv}(T)$ count paths from $i$ using $u\to v$ minus those using $v\to u$. This is the coefficient of $b_{uv}$ when the two orientations are combined. The transposition $\tau=(u\ v)$ fixes $i$ and sends the path to $j$ onto the path to $\tau(j)$ in $\tau T$. Since all destinations occur in the sum, this reverses every traversal of the selected edge without changing their total number. Thus
\[
 d_{uv}(\tau T)=-d_{uv}(T),\qquad \E d_{uv}(T)=0.
\]
This argument includes fixed trees, for which the coefficient must vanish.

\paragraph{Edges incident to the root.} Let $m_k(T)$ count destinations whose path starts with $i\to k$. A simple path cannot revisit its root, so this is exactly the coefficient of $b_{ik}$. Each of the $n-1$ nonempty paths contributes one first step. Hence
\[
 \sum_{k\ne i}m_k(T)=n-1.
\]
Permutations fixing $i$ act transitively on the remaining labels. Consequently all $\E m_k(T)$ have a common value $c$, and $(n-1)c=n-1$ gives $c=1$.

Combining the two contributions in \eqref{eq:root} yields
\[
 n\E y_i^T=\sum_{k\ne i} b_{ik}=ny_i^{K_n}.
\]
Exponentiating the mean of the logarithms proves \eqref{eq:main}.
\end{proof}
\section{Connected graphs and the graph of graphs}\label{sec:graphs}
\subsection{Levels and single-edge extensions}
Put $N=\binom n2$. For $n-1\le k\le N$, define
\[
 \mathcal C_k=\{G:V(G)=V,\ E(G)\subseteq E(K_n),\ G\text{ connected},\ |E(G)|=k\}.
\]
Form a directed graph of graphs with vertex set $\bigcup_{k=n-1}^N\mathcal C_k$. Draw an arc from $G$ to $H$ precisely when $E(H)=E(G)\cup\{e\}$ for a missing edge $e$. Arrange the levels from top to bottom in increasing order of $k$. The first row consists of spanning trees; the next, when present, consists of connected unicyclic graphs. The last row contains only $K_n$. Every connected graph occurs: start with one of its spanning trees and add its remaining edges in any order.

This construction is the directed cover diagram of connected labeled graphs ordered by edge inclusion. Although it can be viewed as a multigraph, at the labeled level each adjacent pair determines a unique added edge. Multiple arcs may arise if isomorphic vertices are identified and all original arcs are retained. We keep the labeled vertices distinct and count each graph once, irrespective of how many paths lead to it.

\subsection{A single connected isomorphism class}
For any connected graph $G$, the incomplete logarithmic least squares method (ILLSM) uses exactly the observed edges in \eqref{eq:objective}. Write $\mathcal S(G)$ for its set of spanning trees and $\tau(G)=|\mathcal S(G)|$. The spanning-tree identity of Boz\'oki and Tsyganok \cite{bt}, expressed in our centered log coordinates, is
\begin{equation}\label{eq:bt}
 y^G=\frac{1}{\tau(G)}\sum_{T\in\mathcal S(G)}y^T.
\end{equation}
Indeed, taking logarithms of a geometric aggregate gives the arithmetic mean of the log vectors up to a common additive constant. Centering removes that constant. The comparisons on each tree are restrictions of the same matrix $A$.

\begin{theorem}[Relabelings of any connected graph]\label{thm:connected}
Let $G$ be any connected simple graph on $V$, and let $\orb(G)=\{\sigma G:\sigma\in S_n\}$ be its set of distinct labelings. For every positive reciprocal matrix $A$ and every $i\in V$,
\[
 {\left(\prod_{H\in\orb(G)}w_i^H\right)^{1/|\orb(G)|}
 =w_i^{K_n}=\left(\prod_{j=1}^n a_{ij}\right)^{1/n}.}
\]
\end{theorem}
\begin{proof}
Every $H\in\orb(G)$ occurs exactly $|\operatorname{Aut}(G)|$ times among the $n!$ permutations: if $\sigma_0G=H$, the permutations producing $H$ are precisely $\sigma_0\operatorname{Aut}(G)$. Thus averaging over distinct labelings is equivalent to averaging over permutations. Moreover, $T\mapsto\sigma T$ is a bijection from $\mathcal S(G)$ onto $\mathcal S(\sigma G)$. Applying \eqref{eq:bt} and interchanging finite sums gives
\begin{align*}
 \frac1{|\orb(G)|}\sum_{H\in\orb(G)}y^H
 &=\frac1{n!}\sum_{\sigma\in S_n}y^{\sigma G}\\
 &=\frac1{n!\,\tau(G)}\sum_{\sigma\in S_n}\sum_{T\in\mathcal S(G)}y^{\sigma T}\\
 &=\frac1{\tau(G)}\sum_{T\in\mathcal S(G)}
 \left(\frac1{n!}\sum_{\sigma\in S_n}y^{\sigma T}\right).
\end{align*}
For each fixed $T$, the inner mean is uniform over its distinct labelings by the same multiplicity argument, now using $\operatorname{Aut}(T)$. By Theorem~\ref{thm:main} it equals $y^{K_n}$, regardless of the shape of $T$. The outer mean is therefore $y^{K_n}$ as well. Exponentiating coordinatewise proves the claim.
\end{proof}
The proof does not assume that $y^{\sigma G}=\sigma y^G$: the data remain fixed. Nor does it require the spanning trees of $G$ to have the same shape.

\subsection{Every row has the same geometric aggregate}
\begin{corollary}[Fixed number of edges]\label{cor:level}
For each integer $k$ with $n-1\le k\le\binom n2$, the coordinatewise geometric mean of the product-normalized ILLSM vectors over all distinct connected labeled graphs in row $\mathcal C_k$ satisfies
\[
 {\left(\prod_{H\in\mathcal C_k}w_i^H\right)^{1/|\mathcal C_k|}
 =w_i^{K_n}\qquad(i\in V).}
\]
\end{corollary}
\begin{proof}
Relabeling preserves connectivity and edge count. Choose one representative $G_r$ from each isomorphism class in $\mathcal C_k$, $1\le r\le s$, and put $q_r=|\orb(G_r)|$. These orbits partition the row, so $\sum_r q_r=|\mathcal C_k|$. By Theorem~\ref{thm:connected},
\[
 \frac1{|\mathcal C_k|}\sum_{H\in\mathcal C_k}y^H
 =\sum_{r=1}^s\frac{q_r}{|\mathcal C_k|}
 \left(\frac1{q_r}\sum_{H\in\orb(G_r)}y^H\right)
 =\sum_{r=1}^s\frac{q_r}{|\mathcal C_k|}y^{K_n}=y^{K_n}.
\]
Exponentiation gives the stated identity.
\end{proof}
At $k=n-1$ this recovers the all-tree identity; at $k=N$ it is tautological. For example, on four vertices the four-edge row contains three labeled cycles and twelve labeled triangles with a pendant vertex (four choices of leaf and three choices of attachment). The two classes have four and three spanning trees per graph, respectively. Their log means nevertheless coincide, and the row gives the two classes weights $3/15$ and $12/15$, not weights proportional to their numbers of spanning trees.

\begin{figure}[ht]
\centering
\includegraphics[width=\textwidth]{whole-in-part.png}
\caption{graphical summary: the aggregated weight vectors of any two rectangular frames are equal.}
\end{figure}

\end{document}